\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{negc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Information shared across a cut of a spin glass},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, ground states, mutual information, common information, area law}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\La}{\Lambda}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Information shared across a cut of a spin glass}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25549452}{doi:10.5281/zenodo.25549452}}
\begin{document}
\maketitle
\begin{abstract}
Split the sites of a box in \(\Z^d\), \(d\ge2\), into two parts joined by \(m\) nearest-neighbor bonds. How many bits do the spins on the two sides share in an Ising spin glass with independent symmetric couplings and no field? The Markov property gives the upper bound \(m\). We show that at zero temperature the answer depends on whether the law of the couplings has atoms. If it has an atom and is not concentrated at zero, as for couplings \(\pm J\), then for each cut fixed in advance the two sides share at least \(cm\) bits, simultaneously at all temperatures below any given bound and in the uniform measure on ground states. This holds outside an event of probability at most \(e^{-\kappa m}\), with positive constants \(c\) and \(\kappa\) that do not depend on the size of the box or on the cut. In the ground states at least \(cm\) bonds across the cut have fixed relative signs, and the spins on them form a string that can be read from either side and has min-entropy at least \(cm\). If the law has no atoms, the two sides share exactly one bit at zero temperature, for every cut. The main step of the proof is a finite pattern of couplings around a given bond that forces its two spins to agree in every ground state, leaves both common values possible, and does so for every configuration outside. It consists of nested layers of frustrated squares in which any excess of broken bonds has to double from one layer to the next.
\end{abstract}

\section{Introduction}

\subsection{The question and the answer}

Let \(\La=[1,L]^d\subset\Z^d\) with \(d\ge2\) fixed, with its nearest-neighbor edges and free boundary conditions. Independent real couplings \(J_e\) with a common symmetric law \(\mu\ne\delta_0\) sit on the edges, and a spin configuration \(\sigma\in\{-1,1\}^\La\) has energy
\[
 H_J(\sigma)=-\sum_{e=xy}J_e\sigma_x\sigma_y .
\]
This is the Edwards--Anderson model \cite{EA} without a field. For fixed couplings let \(P_\beta\propto e^{-\beta H_J}\) be the Gibbs measure at inverse temperature \(\beta<\infty\), and let \(P_\infty\) be the uniform measure on the finite set of ground states, that is, of minimizers of \(H_J\).

Split \(\La\) into two nonempty parts \(A\) and \(B\), and let \(m\ge1\) be the number of edges between them. Write \(X=\sigma_A\) and \(Y=\sigma_B\) for the two halves of a configuration. We ask how much information \(X\) and \(Y\) share when the couplings are known. There are several ways to measure this, all in bits here. For a law \(P\) of a pair \((X,Y)\) on finite sets let
\begin{itemize}
\item \(I(P)\) be the mutual information of \(X\) and \(Y\);
\item \(C(P)\) be Wyner's common information \cite{Wyner}, the infimum of \(I(X,Y;W)\) over all finite random variables \(W\) given which \(X\) and \(Y\) are independent;
\item \(h(P)=-2\log_2\norm{\sqrt P}\), where \(\sqrt P\) is the matrix with entries \(\sqrt{P(x,y)}\) and \(\norm{\cdot}\) is the operator norm, that is, the largest singular value.
\end{itemize}
The number \(2^{-h(P)/2}\) is the largest affinity \(\sum_{x,y}\sqrt{P(x,y)\,a(x)\,b(y)}\) of \(P\) with a product law \(a\otimes b\). So \(h(P)\) vanishes exactly when \(X\) and \(Y\) are independent. It is the measure of dependence \(J_{1/2}\) of Lapidoth and Pfister \cite[Lemma~6]{LP}. Always \(h\le I\le C\) (Lemma~\ref{le:chain}), so a lower bound for \(h\) is the strongest of the three. We say that \(\mu\) has an atom if \(\mu(\{a\})>0\) for some real \(a\).

\Needspace{12\baselineskip}
\begin{theorem}\label{th:atom}
Let \(d\ge2\) and \(b>0\), and let \(\mu\ne\delta_0\) be symmetric with an atom. There are constants \(c,\kappa>0\) and \(L_0\), depending only on \(d\), \(b\) and \(\mu\), such that for every \(L\ge L_0\) and every fixed partition \(\La=A\cup B\) with \(m\ge1\) edges between the parts, the following holds with probability at least \(1-e^{-\kappa m}\) over the couplings.
\begin{enumerate}
\item[(a)] \(cm\le h(P_\beta)\le I(P_\beta)\le C(P_\beta)\le m\) for all \(\beta\in[b,\infty]\).
\item[(b)] There are \(r\ge cm\) pairwise disjoint edges \(u_iv_i\) with \(u_i\in A\), \(v_i\in B\), and signs \(s_i\), all determined by the couplings and the partition, such that \(\sigma_{v_i}=s_i\sigma_{u_i}\) for all \(i\) in every ground state, and
\[
 \max_{z\in\{-1,1\}^r}P_\infty\bigl(\sigma_{u_1}=z_1,\dots,\sigma_{u_r}=z_r\bigr)\le2^{-cm} .
\]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{th:atomless}
If \(\mu\) has no atom, then almost surely \(h(P_\infty)=I(P_\infty)=C(P_\infty)=1\) for every partition of \(\La\) into two nonempty parts.
\end{theorem}

For the cut of the box by a hyperplane, \(m=L^{d-1}\), and by the Borel--Cantelli lemma the bounds of Theorem~\ref{th:atom} hold almost surely for all large \(L\). The same is true for any sequence of cuts fixed in advance with \(m/\log L\to\infty\).

Part (b) says that at zero temperature the two sides hold a common string. The vector \((\sigma_{u_1},\dots,\sigma_{u_r})\) is a function of \(X\), and since the signs \(s_i\) are known it is also a function of \(Y\). Its Shannon entropy is at least its min-entropy, hence at least \(cm\). So the common information of G\'acs and K\"orner \cite{GK}, which counts only what both sides can compute exactly, is also at least \(cm\) at \(\beta=\infty\). We do not claim that the coordinates of the string are independent or fair. At finite \(\beta\) every configuration has positive probability, and no nonconstant function of \(X\) equals a function of \(Y\) with probability one. There part (a) is the right statement.

\subsection{Comments on the statement}

\paragraph{The upper bound is known.} For Gibbs measures with interactions of finite range the information between a region and its complement is at most the entropy of the sites of the region that interact with the outside. Wolf, Verstraete, Hastings and Cirac \cite[Eq.~(2)]{WVHC} derive this from the Markov property and call it an area law. Similar bounds hold for the information that the spins in a window carry about the pure state of a spin glass. H\"oller and Read \cite{HR} found one for Ising spins at all temperatures, and Read \cite{Read} for more general interactions at positive temperature. Theorem~\ref{th:atom} is a bound in the other direction.

\paragraph{Why low temperature is the issue.} If all couplings satisfy \(a\le|J_e|\le M\) with \(a>0\), then for \(\beta\) in a compact subset of \((0,\infty)\) a lower bound of order \(m\) follows by conditioning on all spins except those on well separated pairs across the cut. This works for every choice of signs, and a version of it is one step of our proof. As \(\beta\to\infty\) such a pair can freeze, and the bound degenerates. In general it has to, because in the ferromagnet \(J_e=1\) the ground states share one bit however large \(m\) is, and Theorem~\ref{th:atomless} shows the same for couplings without atoms. A lower bound that survives at zero temperature needs pairs which stay undecided, and frustration has to provide them.

\paragraph{Degeneracy alone is not enough.} It has been known since Avron, Roepstorff and Schulman \cite{ARS} that the number of ground states of the \(\pm J\) model on the square lattice typically grows exponentially with the volume. Pack and Puri \cite{PP} improved the bound with small patterns of couplings that admit a flip in every ground state. See also \cite{LV} for the largest possible degeneracy on square and cubic lattices, and \cite{VOWN} for upper bounds on the residual entropy that interpolate between discrete and continuous couplings. A large number of ground states does not by itself connect the two sides, since a uniform product measure has many states and no shared information. Conversely, the bonds with the same status in every ground state, studied numerically in \cite{Roma} for the \(\pm J\) model, need not carry many bits. For couplings without atoms all bonds are of this kind and only one bit is shared. We need pairs across the cut that are rigid relative to each other and free as a pair.

\paragraph{Couplings without atoms at positive temperature.} Theorem~\ref{th:atomless} is an exact statement in finite volume and at zero temperature. It does not say what happens when \(L\to\infty\) at small fixed temperature. For the cut by a central hyperplane this is treated in the preprint \cite[Theorem~7]{P}. There \(I(P_\beta)/m\) tends to zero almost surely when first \(L\to\infty\) and then \(\beta\to\infty\), for any \(\mu\) without atoms, and for standard Gaussian couplings and \(\beta\ge1\) the bounds there show that, almost surely for all large \(L\), \(I(P_\beta)\) is of order \(m/\beta\) once \(m/\beta\) exceeds a large multiple of \(\log L\). For \(\pm J\) couplings it stays of order \(m\).

\paragraph{Dimension one.} The assumption \(d\ge2\) is needed. On a free chain with nonzero couplings there are only two ground states, so \(\pm J\) couplings share one bit there.

\paragraph{Entanglement.} The unit vector \(\sum_\sigma\sqrt{P_\beta(\sigma)}\,|\sigma\rangle\) is a quantum state of Rokhsar--Kivelson type \cite{CCMP}. The largest eigenvalue of its reduced density matrix on \(A\) is \(\norm{\sqrt{P_\beta}}^2=2^{-h(P_\beta)}\), and its Schmidt rank is at most \(2^m\) (Lemma~\ref{le:chain}). So under the conclusion of Theorem~\ref{th:atom} its entanglement entropy across the cut lies between \(cm\) and \(m\), uniformly for \(\beta\in[b,\infty]\). For ground spaces of quantum Hamiltonians there are upper bounds on the mutual information of the uniform mixture, under suitable assumptions, which do not depend on the degeneracy \cite{AFJ}.

\subsection{Idea of the proof}\label{sec:idea}

Suppose \(\mu\) has an atom at \(a>0\). By symmetry it has one at \(-a\) as well. If we can find a box around a crossing bond \(uv\) and a pattern of signs in it such that
\begin{enumerate}
\item[(i)] \(\sigma_u=\sigma_v\) in every energy minimizer inside the box,
\item[(ii)] both common values occur among the minimizers,
\end{enumerate}
\emph{whatever the spins outside the box and the couplings leading out of it are}, then the rest is soft. A positive fraction of the \(m\) crossing bonds have disjoint boxes with this pattern, up to an exponentially small probability. Given the spins outside, these boxes are independent, each contributes a definite amount to \(h\), and the contributions add up (Lemma~\ref{le:product}).

The difficulty is the phrase in italics. A pattern of bounded size has a boundary, and the outside can pull on it with an energy of the order of the boundary. We use nested boxes \(C_0\subset C_1\subset\dots\subset C_K\) with \(uv\) inside \(C_0\). All couplings are \(+a\) except that the bonds leaving each \(C_j\), \(j<K\), are grouped into squares, and in each square one of the two outgoing bonds is \(-a\) (Figure~\ref{fig}). Each square must contain a broken bond, and constant spins break exactly one bond per square. If the spins just outside \(C_j\) agree along each square, then the outgoing bonds of \(C_j\) have no preference between the constant states \(+\) and \(-\) in \(C_j\). This is how (ii) comes about.

For (i) we compare a minimizer with the configurations in which \(C_j\) is overwritten by a constant. If the minimizer breaks more bonds in \(C_j\) than necessary, then overwriting saves this excess, up to a correction from the inner edges of the squares. It can only fail to lower the energy if at least as many squares have disagreeing spins on their outer side. Each such disagreement forces a further broken bond on a short detour through the next layer. So the excess at least doubles from one layer to the next. After \(K\) layers it would exceed the number of squares, which grows only polynomially in \(K\). Hence there is no excess at all in the core, and \(\sigma_u=\sigma_v\).

Patterns that act independently of the outside have been used before. A module of Pack and Puri \cite[Definition~3.1]{PP} is a finite pattern of \(\pm J\) couplings in which, whatever the couplings outside, every ground state can be changed into another one by flipping spins of the pattern. This gives degeneracy, but it does not make a given pair rigid. Another pattern appears in work of Gandolfi, Newman and Stein on zero-temperature dynamics \cite[Section~3]{GNS}. They find a \(6\times6\) square with \(\pm J\) couplings in which, for every spin configuration, some spin can flip without raising the energy. They consider single spin flips and we consider global minimizers, and the constructions are different.

Lemmas~\ref{le:group} and~\ref{le:product}, the two-by-two estimate \eqref{eq:two} and the compactness argument at intermediate temperature were used for Gaussian couplings in \cite[Appendix~A]{P}. The proofs here are self-contained.

\section{Three facts about \texorpdfstring{\(h\)}{h}}\label{sec:tools}

The inequality \(h\le I\) and Lemma~\ref{le:group} are special cases of results of Lapidoth and Pfister, who show that \(J_\alpha\) is symmetric, satisfies the data processing inequality and is nondecreasing in \(\alpha\) with \(J_1=I\) \cite[Lemmas~3, 4, 7 and~9]{LP}. We include the short proofs.

\begin{lemma}\label{le:chain}
For every law \(P\) of a pair \((X,Y)\) on finite sets, \(h(P)\le I(P)\le C(P)\). For \(X=\sigma_A\), \(Y=\sigma_B\) under \(P_\beta\), \(0\le\beta\le\infty\), one has \(C(P_\beta)\le m\), and the matrix \(\sqrt{P_\beta}\) has rank at most \(2^m\).
\end{lemma}
\begin{proof}
Let \(P_X,P_Y\) be the marginals. Testing the operator norm on the unit vectors \(\sqrt{P_X}\) and \(\sqrt{P_Y}\) and using Jensen's inequality for the convex function \(t\mapsto2^{-t/2}\),
\[
 \norm{\sqrt P}\ge\sum_{P(x,y)>0}P(x,y)\sqrt{\frac{P_X(x)P_Y(y)}{P(x,y)}}\ge2^{-I(P)/2},
\]
since \(I(P)\) is the \(P\)-average of \(\log_2\bigl(P/(P_X\otimes P_Y)\bigr)\). This is \(h\le I\). If \(X\) and \(Y\) are independent given \(W\), the data processing inequality gives \(I(X;Y)\le I(X;W)\le I(X,Y;W)\), hence \(I\le C\).

In the spin system let \(W\) be the configuration on the sites of \(A\) that have a neighbor in \(B\). There are at most \(m\) such sites. Given \(W=w\), the energy is a function of \(X\) plus a function of \(Y\), so \(X\) and \(Y\) are independent. This also holds at \(\beta=\infty\), because the ground states with \(W=w\), if there are any, are the pairs in which \(X\) and \(Y\) minimize the two functions separately. Since \(W\) is a function of \(X\), \(C(P_\beta)\le I(X,Y;W)\), which is the entropy of \(W\) and at most \(m\). Moreover \(\sqrt{P_\beta}\) is the sum over the at most \(2^m\) values \(w\) of its restrictions to the rows with \(W=w\), and each of these has rank at most one.
\end{proof}

\begin{lemma}\label{le:group}
If \(f\) and \(g\) are functions on the two finite sets, then \(h(P)\) is at least \(h\) of the law of \((f(X),g(Y))\).
\end{lemma}
\begin{proof}
Let \(u,v\) be unit vectors. Let \(u_s\) be the restriction of \(u\) to \(\{f=s\}\), and \(v_t\) that of \(v\) to \(\{g=t\}\). The block of \(\sqrt P\) on \(\{f=s\}\times\{g=t\}\) has Frobenius norm \(P(f(X)=s,g(Y)=t)^{1/2}\), which bounds its operator norm. So \(|\langle u,\sqrt P\,v\rangle|\le\sum_{s,t}P(f(X)=s,g(Y)=t)^{1/2}|u_s||v_t|\). The vectors \((|u_s|)_s\) and \((|v_t|)_t\) are unit vectors, and the claim follows.
\end{proof}

\begin{lemma}\label{le:product}
Let \(S_1,\dots,S_n\subset\La\) be disjoint sets with no edge between two different ones, and let \(\zeta\) be the configuration outside their union. Under \(P_\beta\), \(0\le\beta\le\infty\), the spins in the \(S_i\) are independent given \(\zeta\). Let \(P_i^\zeta\) be the conditional law on \(S_i\), as a law of the pair \((\sigma_{S_i\cap A},\sigma_{S_i\cap B})\). Then
\[
 2^{-h(P_\beta)}\le\E_{P_\beta}\prod_{i=1}^n2^{-h(P_i^\zeta)} .
\]
\end{lemma}
\begin{proof}
Given \(\zeta\), the energy is a sum of functions of the spins in the separate \(S_i\). This gives independence for \(\beta<\infty\). For \(\beta=\infty\), if \(\zeta\) extends to a ground state, then the ground states that extend \(\zeta\) are exactly the combinations of separate minimizers in the \(S_i\).

Write \(\zeta=(\xi,\eta)\) for the parts of \(\zeta\) in \(A\) and in \(B\), and divide \(\sqrt{P_\beta}\) into blocks according to \(\xi\) and \(\eta\). The block \((\xi,\eta)\) is \(P_\beta(\xi,\eta)^{1/2}\) times the tensor product of the matrices \(\sqrt{P_i^\zeta}\). Its squared norm \(N_{\xi\eta}^2\) is therefore \(P_\beta(\xi,\eta)\prod_i2^{-h(P_i^\zeta)}\), and it is zero when \(P_\beta(\xi,\eta)=0\). For unit vectors \(u,v\) with pieces \(u_\xi,v_\eta\), the Cauchy--Schwarz inequality gives
\[
 |\langle u,\sqrt{P_\beta}\,v\rangle|\le\sum_{\xi,\eta}N_{\xi\eta}|u_\xi||v_\eta|\le\Bigl(\sum_{\xi,\eta}N_{\xi\eta}^2\Bigr)^{1/2}\Bigl(\sum_{\xi,\eta}|u_\xi|^2|v_\eta|^2\Bigr)^{1/2}=\Bigl(\sum_{\xi,\eta}N_{\xi\eta}^2\Bigr)^{1/2} .
\]
The last sum is the expectation in the claim.
\end{proof}

We will apply Lemma~\ref{le:product} to blocks whose \(h\) is bounded below by that of a law of two spins. For a law on \(\{-1,1\}^2\) with probabilities \(p_{st}\), the matrix \((\sqrt{p_{st}})\) has squared singular values \(\lambda\ge\lambda'\) with \(\lambda+\lambda'=1\) and \(\lambda\lambda'=\delta^2\), where \(\delta\) is its determinant. Since \(\lambda\le1\) we have \(\lambda'\ge\delta^2\), so
\begin{equation}\label{eq:two}
 2^{-h}=\lambda\le1-\delta^2 ,\qquad \delta=\sqrt{p_{++}p_{--}}-\sqrt{p_{+-}p_{-+}} .
\end{equation}

\section{A pair that is rigid and free}\label{sec:pattern}

We call an edge \(xy\) of \(\La\) \emph{internal} to a set \(C\subset\La\) if \(x,y\in C\), and we say that it \emph{leaves} \(C\) if exactly one of \(x,y\) is in \(C\). A bond is \emph{broken} in \(\sigma\) if \(J_{xy}\sigma_x\sigma_y<0\).

\begin{proposition}\label{pr:pattern}
Let \(d\ge2\). There is an integer \(D=D(d)\) such that for every \(L\ge4D\) and every edge \(e=uv\) of \(\La\) there are a box \(C\subset\La\) with sides of at most \(D\) sites and signs \(s_f\) for the edges \(f\) internal to \(C\), with the following properties. All edges of \(\La\) that contain \(u\) or \(v\) are internal to \(C\), and \(s_e=+1\). Let \(a>0\) and \(J_f=as_f\) for all \(f\) internal to \(C\). For all values of the other couplings and every spin configuration outside \(C\), consider the energy as a function of the spins in \(C\).
\begin{enumerate}
\item[(i)] Every minimizer has \(\sigma_u=\sigma_v\).
\item[(ii)] There is a minimizer with \(\sigma_u=\sigma_v=1\) and one with \(\sigma_u=\sigma_v=-1\).
\item[(iii)] Every configuration with \(\sigma_u\ne\sigma_v\) has energy at least \(2a\) above the minimum.
\end{enumerate}
\end{proposition}

Property (iii) contains (i). The rest of this section is the proof.

\subsection{The nested boxes}

Choose an integer \(K\ge2\) so large that, with \(D=16K+8\),
\begin{equation}\label{eq:K}
 2^{K-2}>2dD^{d-1} .
\end{equation}
Put \(M=8K+8\), an even number. In each coordinate direction we choose an interval of \(M\) sites that contains the projection of \(e\). This projection is \(\{p\}\) or \(\{p,p+1\}\) for some \(p\).
\begin{itemize}
\item Start with the interval from \(p-M/2+1\) to \(p+M/2\). If at least \(4K\) sites of \([1,L]\) lie beyond each of its ends, keep it.
\item If fewer than \(4K\) sites lie below it, or if it is not contained in \([1,\infty)\), replace it by \([1,M]\). In this case \(p-M/2<4K\), so \(p+1\le4K+M/2=M-4\).
\item If fewer than \(4K\) sites lie above it, or if it is not contained in \((-\infty,L]\), replace it by \([L-M+1,L]\). In this case \(L-p-M/2<4K\), so \(p\ge L-M+5\).
\end{itemize}
The last two cases exclude each other because \(L\ge4D\). We call an end of the interval \emph{flush} if it equals \(1\) or \(L\) after a replacement. In every case at least \(4K\) sites of \([1,L]\) lie beyond an end that is not flush, and the projection of \(e\) stays at least two steps away from such an end.

Let \(C_0\) be the product of these \(d\) intervals. For \(0\le j<K\) let \(C_{j+1}\) be obtained from \(C_j\) by moving every end that is not flush outward by four sites, while flush ends stay. All \(C_j\) with \(j\le K\) are contained in \(\La\), and their sides are even and at most \(M+8K=D\). For \(j<K\) at least four sites of \([1,L]\) lie beyond each end of \(C_j\) that is not flush. We set \(C=C_K\). A face of \(C_j\) with \(j<K\) is \emph{active} if the corresponding end is not flush. The edges that leave \(C_j\) are exactly those that go outward from the sites on active faces, one for each site and each active face on which it lies.

\subsection{Squares and detours}

Fix \(j<K\) and an active face of \(C_j\) with outward unit normal \(n=\pm e_i\). Let \(t=e_{i+1}\), where the index is taken cyclically in \(1,\dots,d\). As the sides are even, the sites of the face are divided into pairs \(\{x,x+t\}\) of consecutive sites in direction \(t\). For each pair consider the square with
\begin{align*}
 &\text{an \emph{inner} edge }\{x,x+t\},\qquad \text{an \emph{outer} edge }\{x+n,x+t+n\},\\
 &\text{and two \emph{crossing} edges }\{x,x+n\},\ \{x+t,x+t+n\} .
\end{align*}
Its \emph{detour} is the path of three edges from \(x+n\) through \(x+2n\) and \(x+t+2n\) to \(x+t+n\). See Figure~\ref{fig}. Let \(\mathcal Q_j\) be the set of these squares for all active faces of \(C_j\), and \(N_j=|\mathcal Q_j|\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,font=\footnotesize]
\fill[ink!9] (-0.4,-0.4) rectangle (5.45,5.45);
\draw[gray!45] (-0.4,-0.4) grid[step=1] (9.45,9.45);
\draw[ink,densely dashed] (-0.4,9.5)--(9.5,9.5)--(9.5,-0.4);
\draw[ink] (-0.4,5.45)--(5.45,5.45)--(5.45,-0.4);
\foreach \y in {0,2,4}{
 \draw[ink,line width=1.1pt] (5,\y)--(6,\y) (6,\y)--(6,\y+1) (5,\y+1)--(5,\y);
 \draw[negc,line width=1.7pt] (5,\y+1)--(6,\y+1);
 \draw[ink,densely dotted,line width=1.2pt] (6,\y)--(7,\y)--(7,\y+1)--(6,\y+1);
}
\foreach \x in {0,2,4}{
 \draw[ink,line width=1.1pt] (\x,5)--(\x,6) (\x,6)--(\x+1,6) (\x+1,5)--(\x,5);
 \draw[negc,line width=1.7pt] (\x+1,5)--(\x+1,6);
 \draw[ink,densely dotted,line width=1.2pt] (\x,6)--(\x,7)--(\x+1,7)--(\x+1,6);
}
\foreach \x in {0,...,5} \foreach \y in {0,...,5} \fill[ink] (\x,\y) circle (1.6pt);
\node[ink,fill=ink!9,inner sep=1.5pt] at (2.5,2.5) {\(C_j\)};
\node[ink,fill=white,inner sep=1.5pt] at (8.5,8.5) {\(C_{j+1}\)};
\end{tikzpicture}
\caption{The corner of \(C_j\) between two active faces for \(d=2\). The shaded sites belong to \(C_j\), and the dashed line bounds \(C_{j+1}\). Each square (thick) contains two of the bonds leaving \(C_j\), of which one is \(-a\) (red). All other bonds are \(+a\). The detours are dotted. The next squares sit on the boundary of \(C_{j+1}\).}
\label{fig}
\end{figure}

\begin{lemma}\label{le:disjoint}
\begin{enumerate}
\item[(a)] Every edge that leaves \(C_j\), \(j<K\), is a crossing edge of exactly one square in \(\mathcal Q_j\).
\item[(b)] All squares in \(\mathcal Q_0\cup\dots\cup\mathcal Q_{K-1}\) have pairwise disjoint edge sets.
\item[(c)] For fixed \(j<K\) the detours are pairwise edge-disjoint. Their edges are not internal to \(C_j\), are internal to \(C_{j+1}\), and do not belong to any square.
\item[(d)] The squares in \(\mathcal Q_j\) are contained in \(C_{j+1}\). For \(j+1<K\) no inner edge of a square in \(\mathcal Q_{j+1}\) belongs to a square or detour of stage \(j\) or is internal to \(C_j\).
\end{enumerate}
\end{lemma}
\begin{proof}
A site outside \(C_j\) that lies on a square or detour of an active face has exactly one coordinate outside the range of \(C_j\), by one or two steps, and this determines the face. So squares and detours of different active faces of \(C_j\) share no edge with an endpoint outside \(C_j\). Within one face different pairs have disjoint squares and detours, because the pairs are disjoint and the outer vertices are translates of them. This proves (a) and the first claim of (c). The inner edges of different faces are different too. For opposite faces this is clear. For faces with normals \(\pm e_i\) and \(\pm e_{i'}\), \(i\ne i'\), the inner edges have the different directions \(e_{i+1}\) and \(e_{i'+1}\). So the squares in \(\mathcal Q_j\) are pairwise edge-disjoint.

The vertices of squares and detours of stage \(j\) lie in \(C_j\) or at most two steps outside an active face. All of them are in \(C_{j+1}\), because active faces advance by four steps. An active face of \(C_{j'}\) with \(j'>j\) lies at least four steps outside the corresponding face of \(C_j\). Hence every edge of a square in \(\mathcal Q_{j'}\) has both endpoints at least four steps outside some face of \(C_j\). It is neither internal to \(C_j\) nor part of a square or detour of stage \(j\). This gives (b) and (d). It also shows that a detour of stage \(j\) has no edge in a square of a later stage. It has none in a square of stage \(j\), since each of its edges has an endpoint two steps outside \(C_j\), and none in a square of an earlier stage, since those are contained in \(C_j\).
\end{proof}

We now fix the signs. In every square of every stage give the sign \(-1\) to one of the two crossing edges, and give the sign \(+1\) to all other edges internal to \(C\). Then the product of the signs around each square is \(-1\), so \emph{every square contains at least one broken bond}, for every spin configuration. If the spins are constant on \(C_j\), then the broken bonds internal to \(C_j\) are its bonds of sign \(-1\), one in each square of an earlier stage, since the squares in \(\mathcal Q_0,\dots,\mathcal Q_{j-1}\) are contained in \(C_j\) and the crossing edges of later squares are not internal to \(C_j\).

The edge \(e\) is internal to \(C_0\). By the choice of the intervals \(u\) and \(v\) are not on an active face of \(C_0\). So \(e\) is not an inner edge of \(\mathcal Q_0\), its sign is \(+1\), and all edges that contain \(u\) or \(v\) are internal to \(C_0\).

\subsection{The excess doubles}

Let \(\sigma\) be a spin configuration on \(\La\). For \(0\le j\le K\) let \(E_j\) be the number of broken bonds internal to \(C_j\) minus \(N_0+\dots+N_{j-1}\). For \(j<K\) let \(t_j\) be the number of squares in \(\mathcal Q_j\) whose outer edge has two different spins, and \(w_j\) the number of squares in \(\mathcal Q_j\) whose inner edge has two different spins, that is, whose inner edge is broken. Put \(w_K=0\) and
\[
 F_j=E_j-w_j ,\qquad 0\le j\le K .
\]
So \(F_j\) is the number of broken bonds internal to \(C_j\) other than the inner edges of \(\mathcal Q_j\), minus the number of squares of earlier stages.

\begin{lemma}\label{le:grow}
For every \(\sigma\), \(F_0\ge0\) and \(F_{j+1}\ge F_j+t_j\) for \(0\le j<K\).
\end{lemma}
\begin{proof}
There are no squares of earlier stages for \(j=0\), so \(F_0\ge0\). For the second claim we collect broken bonds internal to \(C_{j+1}\) that are not inner edges of \(\mathcal Q_{j+1}\). There are \(F_j+N_0+\dots+N_{j-1}\) of them internal to \(C_j\) and different from the inner edges of \(\mathcal Q_j\). The squares in \(\mathcal Q_j\) contain at least \(N_j\) more. If the outer edge of a square has two different spins, its detour, a path of bonds with sign \(+1\) between the same two sites, contains a broken bond. This gives another \(t_j\). By Lemma~\ref{le:disjoint} these three sets of bonds are disjoint. Subtracting \(N_0+\dots+N_j\) gives the claim.
\end{proof}

\begin{lemma}\label{le:replace}
Let \(0\le j<K\). If neither of the two configurations obtained from \(\sigma\) by setting all spins in \(C_j\) to \(+1\), or all to \(-1\), has lower energy than \(\sigma\), then \(F_j\le t_j\).
\end{lemma}
\begin{proof}
Only bonds internal to \(C_j\) and bonds leaving \(C_j\) are affected. All of them are internal to \(C\) and have modulus \(a\), so the energy changes by \(2a\) times the change in the number of broken bonds. Inside \(C_j\) the replacement lowers this number by \(E_j\).

The bonds that leave \(C_j\) are the crossing edges of \(\mathcal Q_j\). After the replacement, a square whose outer spins agree has exactly one broken crossing edge, for either value of the constant. A square whose outer spins differ has none for one value of the constant and two for the other. So the average over the two values of the number of broken crossing edges is \(N_j\), and for one of the values it is at most \(N_j\). Before the replacement, a square with equal outer spins and equal inner spins has exactly one broken crossing edge. So there were at least \(N_j-t_j-w_j\) broken crossing edges. If the better replacement does not lower the energy, then
\[
 0\le-E_j+N_j-(N_j-t_j-w_j)=t_j+w_j-E_j ,
\]
which is the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:pattern}]
Fix the configuration outside \(C\) and the couplings of edges that are not internal to \(C\). Suppose that none of the \(2K\) replacements of Lemma~\ref{le:replace}, \(0\le j<K\), lowers the energy of \(\sigma\). Then \(F_j\le t_j\) for all \(j<K\). By Lemma~\ref{le:grow} all \(F_j\) are nonnegative and \(F_{j+1}\ge2F_j\) for \(j<K\). Hence
\[
 2^{K-2}F_1\le F_{K-1}\le t_{K-1}\le N_{K-1}\le2dD^{d-1}<2^{K-2} .
\]
As \(F_1\) is a nonnegative integer, \(F_1=0\), and then \(F_0+t_0\le F_1\) gives \(F_0=t_0=0\). By definition of \(F_0\), every bond internal to \(C_0\) that is not an inner edge of \(\mathcal Q_0\) is unbroken. This applies to \(e\), which has sign \(+1\). So \(\sigma_u=\sigma_v\).

If \(\sigma_u\ne\sigma_v\), it follows that one of the replacements lowers the energy. It lowers it by a positive multiple of \(2a\) and changes only spins in \(C\). This proves (iii) and (i).

For (ii) let \(\sigma\) minimize the energy. No replacement lowers it, so \(F_0=t_0=0\) and \(E_0=w_0\). Replace the spins in \(C_0\) by either constant. As \(t_0=0\), the number of broken crossing edges is \(N_0\) afterwards, and it was at least \(N_0-w_0\) before. It increases by at most \(w_0\), while the number of broken bonds internal to \(C_0\) decreases by \(E_0=w_0\). So the energy does not increase, and both replacements are minimizers. One has \(\sigma_u=\sigma_v=1\) and the other \(\sigma_u=\sigma_v=-1\).
\end{proof}

\section{Proof of Theorem~\ref{th:atom}}

The bounds \(h\le I\le C\le m\) are Lemma~\ref{le:chain}. It remains to prove \(h(P_\beta)\ge cm\) and part (b). We treat atoms away from zero first.

\subsection{An atom away from zero}

Let \(\mu(\{a\})=\mu(\{-a\})>0\) with \(a>0\). Let \(D\) be as in Proposition~\ref{pr:pattern}, let \(L\ge4D\), and write \(C(e)\) for the box \(C\) of an edge \(e\).

\paragraph{Many boxes with the pattern.} If every endpoint of an edge \(e\) has distance greater than \(2D+1\) in the maximum norm from every endpoint of \(e'\), then \(C(e)\) and \(C(e')\) are disjoint and no edge joins them. So we can choose, by a deterministic greedy procedure that depends only on the partition, at least \(\alpha m\) crossing edges whose boxes are pairwise disjoint and not joined by edges. Here \(\alpha>0\) depends only on \(d\). Call a chosen edge \emph{good} if the couplings internal to its box are \(a\) times the signs of Proposition~\ref{pr:pattern}. These events are independent, and each has probability at least \(q=\mu(\{a\})^{dD^d}\). By the Chernoff bound at least \(q\alpha m/2\) chosen edges are good, except on an event of probability at most \(e^{-q\alpha m/8}\). From now on we work on the complement of this event, which does not involve \(\beta\). Let \(u_iv_i\), \(i=1,\dots,r\), be the good edges with \(u_i\in A\), \(v_i\in B\), and let \(C^i\) be their boxes. So \(r\ge q\alpha m/2\).

\paragraph{Zero and low temperature.} Let \(V=D^d\) and \(p=2^{-V}\), and choose \(\beta_0\ge b\) with \(2^Ve^{-2\beta_0a}\le p/2\). Let \(\beta\in[\beta_0,\infty]\) and apply Lemma~\ref{le:product} with \(S_i=C^i\). The box \(C^i\) has at most \(2^V\) configurations. Given the outside, a minimizer has at least the average probability, so by Proposition~\ref{pr:pattern}(ii) each of the events \(\sigma_{u_i}=\sigma_{v_i}=1\) and \(\sigma_{u_i}=\sigma_{v_i}=-1\) has conditional probability at least \(p\). By (iii) the event \(\sigma_{u_i}\ne\sigma_{v_i}\) has conditional probability at most \(2^Ve^{-2\beta a}\le p/2\), which is to be read as zero for \(\beta=\infty\). So the conditional law of \((\sigma_{u_i},\sigma_{v_i})\) has \(\delta\ge p-p/2=p/2\) in \eqref{eq:two}. By Lemma~\ref{le:group}, \(2^{-h(P_i^\zeta)}\le1-p^2/4\) for every \(\zeta\) of positive probability, and Lemma~\ref{le:product} gives
\begin{equation}\label{eq:low}
 h(P_\beta)\ge r\log_2\frac1{1-p^2/4},\qquad\beta_0\le\beta\le\infty .
\end{equation}

\paragraph{Intermediate temperature.} Let \(\beta\in[b,\beta_0]\). Now apply Lemma~\ref{le:product} with \(S_i=\{u_i,v_i\}\). These pairs are disjoint and not joined by edges. Given all other spins, the matrix \(\sqrt{P_i^\zeta}\) has entries proportional to
\[
 \exp\Bigl(\frac\beta2(a\,st+f_is+g_it)\Bigr),\qquad s,t\in\{-1,1\},
\]
where \(f_i\) and \(g_i\) are the fields that the other neighbors exert on \(u_i\) and \(v_i\). Since all edges that contain \(u_i\) or \(v_i\) are internal to \(C^i\), \(|f_i|,|g_i|\le2da\). The determinant of this matrix is \(e^{\beta a}-e^{-\beta a}>0\). So for the normalized matrix both singular values are positive, their squares add up to one, and the larger one is less than one. The latter is a continuous function of \((\beta,f_i,g_i)\) on the compact set \([b,\beta_0]\times[-2da,2da]^2\). Hence \(2^{-h(P_i^\zeta)}\le\rho\) with a constant \(\rho<1\), and \(h(P_\beta)\ge r\log_2(1/\rho)\) by Lemma~\ref{le:product}.

Together with \eqref{eq:low} this proves \(h(P_\beta)\ge cm\) for all \(\beta\in[b,\infty]\), on one event of probability at least \(1-e^{-\kappa m}\).

\paragraph{The common string.} The restriction of a ground state to \(C^i\) minimizes the energy given the spins outside \(C^i\). So \(\sigma_{u_i}=\sigma_{v_i}\) in every ground state by Proposition~\ref{pr:pattern}(i), and \(s_i=1\) in part (b). Under \(P_\infty\), given the spins outside all the boxes \(C^i\), the variables \(\sigma_{u_i}\) are independent, and each takes each of its two values with probability at least \(p\), hence at most \(1-p\). So
\[
 P_\infty(\sigma_{u_1}=z_1,\dots,\sigma_{u_r}=z_r)\le(1-p)^r
\]
for all \(z\). This is at most \(2^{-cm}\) after decreasing \(c\), and part (b) follows.

\subsection{An atom at zero}

If \(\mu\) has no atom away from zero, then \(\mu(\{0\})>0\). Since \(\mu\ne\delta_0\) there is \(a_0>0\) with \(\mu(\{|x|\ge a_0\})>0\). As before we choose at least \(\alpha m\) crossing edges, with another \(\alpha>0\) depending only on \(d\), now such that every endpoint of one has graph distance at least three from every endpoint of another. Then the sets of edges that meet two different chosen edges are disjoint. Call a chosen edge \(uv\) good if \(|J_{uv}|\ge a_0\) and all other edges that contain \(u\) or \(v\) have coupling zero. These events are independent and have probability at least \(q=\mu(\{|x|\ge a_0\})\mu(\{0\})^{4d-2}\), and again at least \(q\alpha m/2\) chosen edges are good outside an event of probability at most \(e^{-q\alpha m/8}\).

Let \(u_iv_i\), \(i\le r\), be the good edges and apply Lemma~\ref{le:product} with \(S_i=\{u_i,v_i\}\). For \(J=J_{u_iv_i}\) and \(\beta<\infty\) the matrix \(\sqrt{P_i^\zeta}\) has entries proportional to \(e^{\beta Jst/2}\). Its squared singular values are proportional to \(4\cosh^2(\beta J/2)\) and \(4\sinh^2(\beta J/2)\), so after normalization
\[
 2^{-h(P_i^\zeta)}=\frac{\cosh^2(\beta J/2)}{\cosh(\beta J)}=\frac{1+\sech(\beta J)}2\le\frac{1+\sech(ba_0)}2<1 .
\]
At \(\beta=\infty\) the value is \(\frac12\). This gives \(h(P_\beta)\ge cm\) for all \(\beta\in[b,\infty]\). In every ground state \(\sigma_{v_i}=\sgn(J_{u_iv_i})\sigma_{u_i}\), and under \(P_\infty\) the \(\sigma_{u_i}\) are independent fair signs. This is part (b). \qed

\section{Proof of Theorem~\ref{th:atomless}}

Let \(\sigma\) and \(\sigma'\) be configurations with \(\sigma'\ne\pm\sigma\). Since \(\La\) is connected, there is an edge \(e=xy\) with \(\sigma_x\sigma_y\ne\sigma'_x\sigma'_y\). Then \(H_J(\sigma)-H_J(\sigma')\) equals \(\pm2J_e\) plus a function of the other couplings. As \(\mu\) has no atom, it is almost surely not zero. There are finitely many pairs, so almost surely there are exactly two ground states, \(\sigma\) and \(-\sigma\), each with probability \(\frac12\) under \(P_\infty\).

Let \(A\) and \(B\) be nonempty. The two ground states differ on both sides, so \(\sqrt{P_\infty}\) has exactly two nonzero entries, both equal to \(1/\sqrt2\), in different rows and different columns. Its norm is \(1/\sqrt2\), and \(h(P_\infty)=1\). Let \(W\) be the fair bit that tells which of the two ground states occurs. Given \(W\), both \(X\) and \(Y\) are determined, so \(C(P_\infty)\) is at most the entropy of \(W\), which is \(1\). Lemma~\ref{le:chain} gives \(1=h\le I\le C\le1\). \qed

\section{Limits of the result}\label{sec:limits}

\paragraph{Size of the constants.} We have made no attempt at good constants, and ours are extremely small. For \(d=2\) the smallest \(K\) allowed by \eqref{eq:K} is \(12\), the boxes have sides of up to \(200\) sites, and the constant in \eqref{eq:low} is of the order of \(2^{-80000}\) per good edge, before the probability of a good edge is taken into account. The theorem therefore gives the order of growth in \(m\) and no useful prediction for a system of accessible size. It would be interesting to know the actual number of bits per bond in the \(\pm J\) model at zero temperature.

\paragraph{One cut at a time.} The cut has to be chosen before the couplings are sampled. We do not claim the lower bound simultaneously for all cuts of a given size, or for cuts that depend on the couplings.

\paragraph{No limit is claimed.} We do not prove that \(I(P_\beta)/m\) converges as \(L\to\infty\). The result says nothing about the presence or absence of spin glass order.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, check the geometry of the nested boxes by computer on small examples, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}